\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Real and nonreal zeros of Gamma-weighted set partitions},pdfauthor={Chengyi Fang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\allowdisplaybreaks[2]
\title{Real and nonreal zeros of Gamma-weighted set partitions}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{3 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Give an unordered partition with \(b\) blocks weight
\(\prod_{i=0}^{b-1}(1+i/\kappa)\) and mark each block of size at least
\(j\). This family contains fully ordered partitions at \(\kappa=1\)
and ordinary partitions at \(\kappa=\infty\). For each fixed \(j\),
a positive interval of shapes adjacent to zero has simple negative roots
and the complete \(j\)-step interlacing window at every order.
At every \(j\ge6\), the set of real-rooted shapes is disconnected in
every sufficiently large row. For each sufficiently large finite shape
the fraction of nonreal roots has a row limit. Its leading term is
\(jv/(\pi\eta)\), where
\(\sum_{s=1}^{j-1}\eta^s/s!=\kappa\) and
\(v\cot v=1-\cos(2\pi/(j-1))\).
Two competing families of singularities account for this fraction.
At \(j=9\), exact counts and interval certificates distinguish the
collision of an individual pair in row \(18420\) from a boundary of
the entire real-rooted locus. Row \(18421\) has two explicit
real-rooted tails separated by a certified interval of nonreality.
\end{abstract}

\section{The finite polynomial and the three parameter limits}
Let \(\Pi_n\) be the set of partitions of \([n]\), \(b(\pi)\) its total
number of blocks, and \(k_j(\pi)\) the number of blocks of size at least
\(j\), where \(j\ge2\). Our polynomial and its degree are
\begin{equation}\label{g:def}
 R_{n,j}^{(\kappa)}(t)=
 \sum_{\pi\in\Pi_n}\prod_{i=0}^{b(\pi)-1}(1+i/\kappa)\,t^{k_j(\pi)},
 \qquad d=\lfloor n/j\rfloor .
\end{equation}
Every coefficient through degree \(d\) is positive. At \(\kappa=1\)
the factor is \(b!\), giving every order of all the blocks. At
\(\kappa=\infty\) it is one. For a Gamma variable of shape and rate
\(\kappa\), the factor is its \(b\)-th moment. Write
\[
 X(z)=\sum_{s=1}^{j-1}z^s/s!,\qquad Y(z)=e^z-1-X(z).
\]
Applying the labelled exponential formula conditionally on the block
activity and then integrating gives
\begin{equation}\label{g:egf}
 \sum_{n\ge0}R_{n,j}^{(\kappa)}(t)\frac{z^n}{n!}
   =\bigl(1-(X(z)+tY(z))/\kappa\bigr)^{-\kappa}.
\end{equation}
The binomial expansion also proves this identity formally.
Put \(\HH_{n,j}=\{\kappa>0:R_{n,j}^{(\kappa)}\text{ has only real zeros}\}\).
We distinguish a fixed row and varying \(\kappa\), a fixed positive
shape and growing row, and the subsequent large-shape limit of that row
law. Root multiplicities are included in distributional statements.

Alexandersson's question on ordinary partitions includes all directed
shifts \(1,\ldots,j\), after removing a common zero in his normalization
\cite{alex}. The classification for the ordinary endpoint proves eventual
strict interlacing for each fixed \(j\ge4\), including cutoffs having
finite counterexamples \cite{fang}. The completely ordered problem is
listed separately in the Symmetric Functions Catalog \cite{catalogue}.
Schubr proves the complete directed window at all orders for \(j=2,3,4\),
at sufficiently large orders for every fixed \(j\), and uniformly for
\(j\ge\delta n\) for each fixed \(\delta>0\) \cite[Thms.~1.2--1.4]{schubr}.
His last two conclusions have existential starting ranks. His cyclic
ordering of exponential sections enters our exterior analysis.
Davis's dominant-pole argument gives interlacing for a positive
fraction of the rightmost roots at each fixed cutoff \cite{davis}.
Zuo treats adjacent ordered rows through the first quartic and full
windows at bounded rank-to-cutoff ratio for sufficiently large cutoffs
\cite{zuo,zuowindow}. The ProgramComputer project records consecutive
interlacing at every old rank below \(5j\), and a separate uniform
eventual consecutive theorem \cite{program}. These endpoint results and
their independent overlaps bear on priority whenever \(\kappa=1\).
Our phase transitions concern the continuous physical family
\eqref{g:def}.

\section{Real intervals}
Write \(f\prec g\) for strict alternation with the larger rightmost
root in \(g\). When the degree increases by one, \(g\) has a root in
each outside interval. Constant initial rows use empty root lists.
\begin{theorem}\label{g:small}
For every fixed \(j\ge2\) there is \(\kappa_j>0\) such that for every
\(0<\kappa\le\kappa_j\), every \(n\ge1\), and every \(1\le h\le j\),
\(R_{n,j}^{(\kappa)}\prec R_{n+h,j}^{(\kappa)}\), with all zeros
simple and negative. For every \(\delta>0\) there is also \(N_\delta\)
such that \(n\ge N_\delta,\ \delta n\le j\le n\) gives simple negative
roots simultaneously for every \(0<\kappa\le\infty\).
\end{theorem}

The finite starting order for the second statement is uniform in shape.
The interval in the first statement may depend on \(j\). For \(j=2\)
all ranks have simple negative roots through shape \(1/16\); all shifts
hold through \(10^{-4}\). At each fixed positive finite shape the
two-shift window holds eventually, uniformly on \(0<\kappa\le K\)
for each finite \(K\). The analogous eventual window at \(j=3,4,5\)
holds at every sufficiently large fixed finite shape.

Here is the all-order argument at the small-shape boundary. Under
\(t=j!x/\kappa^{j-1}\), multiplication by \(\kappa^{n-1}\) gives a
polynomial in \((\kappa,x)\). In its constant coefficient in \(\kappa\)
only singleton blocks and \(j\)-blocks survive. The result is
\((n-1)!C_n(x)\), where
\[
 C_n(x)=\sum_{q=0}^{\lfloor n/j\rfloor}\frac{n}{n-(j-1)q}
              \binom{n-(j-1)q}{q}x^q .
\]
Counting tiles on a labelled circle gives
\(C_n=C_{n-1}+xC_{n-j}\), with \(C_0=j\) and
\(C_1=\cdots=C_{j-1}=1\). At a root \(a\) of \(C_m\), summing this
recurrence through \(m+h\) gives
\(C_{m+h}(a)/C_m'(a)=a\sum_{i=1}^h C_{m+i-j}(a)/C_m'(a)<0\).
The preceding window makes the summands nonnegative, and the first
one is positive. Endpoint signs prove the strict window inductively.
Each finite window persists by simplicity and continuity.

Uniformity over all \(n\) requires excluding a first common root
along a parameter path with \(n\to\infty\). The rescaled generating
function is
\[
 \bigl(1-X_\xi(z)-xz^j U(\xi z)\bigr)^{-a},\quad
 X_\xi=\sum_{h=1}^{j-1}\xi^{h-1}z^h/h!,\quad
 U(z)=j!\sum_{s\ge0}z^s/(j+s)! .
\]
The diagonal \(a=\xi=\kappa\) is physical. At \(x=-b\), the limiting
denominator is \(1-z+bz^j\): equal moduli place candidate roots on the
two circles \(|z|=R\) and \(|z-1|=bR^j\). Its principal pair is born
at \(z=j/(j-1)\). Before that point a single real singularity gives
the sign, at the double point the two-root model gives a beta Fourier
transform, and away from it the phase separates shifts. Escaping marks
require the exponential sections at infinity. The uniform estimates at
the three boundaries and the proportional-cutoff proof are in the
accompanying proofs, Parts I and II. The quantifier over unbounded
\(n\) uses all three exclusions.

For a useful finite parameter range, if \(d\ge2\) and
\(j\ge(d+2)^{40d^2}\), all \(0<\kappa\le1\) give \(d\) simple negative
roots. Along \(d^3\log(d+2)=o(\log j)\) the conclusion holds
eventually for all \(0<\kappa\le\infty\). For \(d\le3\) it holds at
every rank through shape one and, by the proportional theorem and
finite continuity, on a common interval \(0<\kappa<\kappa_*\)
with \(\kappa_*>1\). The corresponding finite ordered quartic
calculation proves a common open interval about one through degree
four. The explicit coefficient comparisons and finite Sturm calculation
appear in Part II. Single-row separation in these strips does not
assert directed interlacing of adjacent Gamma rows.

\section{One row, three collisions, and a disconnected neighbor}
\begin{theorem}\label{g:finite}
At \(n=18420,j=9\), the pair obtained by continuity from the nonreal
ordinary pair becomes real as \(\kappa\) decreases through a unique
local collision, with
\[
 \begin{aligned}
 2349711.96337950700&<\kappa_*<2349711.96337956222,\\
 -0.48265844242343247615&<t_*<-0.48265844242343227614 .
 \end{aligned}
\]
A disk following this pair has total multiplicity two throughout
\(0\le 20000000/\kappa\le9\). Another conjugate pair persists near
the collision. The entire row is nonreal-rooted for every
\(\kappa>\kappa_*\). The six complete counts in Table~\ref{g:census}
are exact.
\end{theorem}
\begin{table}[ht]\centering
\caption{The complete degree \(2046\) census at threshold nine,
order \(18420\). All roots in these six rows are simple.}\label{g:census}
\begin{tabular}{rrr}\toprule
Shape \(\kappa\)&Negative roots&Nonreal conjugate pairs\\\midrule
1&2046&0\\250000&2002&22\\1000000&2032&7\\2000000&2040&3\\
2349700&2042&2\\2500000&2040&3\\\bottomrule\end{tabular}
\end{table}

Two further certified collisions occur in
\((625395.09283682162,625395.09283682554)\) and
\((491206.37372709713,491206.37372709956)\).
As \(\kappa\) decreases, the real pair at each of those marks
becomes nonreal. Their identification uses local boxes. The continued
ordinary pair has the additional whole-tube identification of
Theorem~\ref{g:finite}.

We describe the two certificates. With \(A=20000000,\ x=A/\kappa\),
\(t_0=-482341158783/10^{12}\), set
\(G(x,v)=e^{-2285}9^{18420}R_{18420,9}^{(\kappa)}
(t_0+(v-0.371x)/10000)/18420!\).
Enclosures for the constant, linear and quadratic terms and a Cauchy
tail give quadratic dominance on \(|v|=3/2\) throughout \(0\le x\le9\).
Inside the collision rectangle \(G_v=0\) is a unique real graph
by a strict sign of \(G_{vv}\) and opposite endpoint derivative signs.
The derivative of its critical value equals \(G_x\), of strict
constant sign. Opposite signs at the two parameter faces give the
unique double root, and its quadratic Taylor polynomial gives the
square-root splitting. On \(8.50\le x\le8.52\), the independent mark
\(-48113/100000\) has \(RR_{tt}>0\) and \(R_t^2/(RR_{tt})<0.051\).
Since a real-rooted polynomial obeys
\(R_t^2-RR_{tt}\ge0\), the fold is in the interior of the region of
nonreality. Full bounds and rational endpoints are in Part III.

For the census, the width-\(j\) recurrence from \eqref{g:egf} computes
the original row independently of the Fourier jets. With
\(\beta=1/\kappa,\ D=t\partial_t,\ R_m=R_{m,j}^{(\kappa)}\), it is
\begin{align*}
 R_{m+1}={}&(1+\beta m)R_m+(1+\beta)D R_m\\
 &+\sum_{h=1}^{\min(m,j-2)}
     \bigl[\tbinom mh+\beta\tbinom m{h+1}\bigr]R_{m-h}\\
 &+\tbinom m{j-1}\{tR_{m-j+1}+\beta(t-1)D R_{m-j+1}\}.
\end{align*}
Omit unavailable indices. This follows from
\((1-\beta X)F_z=(X+C)F+t(1+\beta C)F_t\), where
\(C=1+(t-1)z^{j-1}/(j-1)!\). Real sign changes and disjoint conjugate
Rouch\'e disks exhaust degree \(2046\) at every tabulated shape.
Thus the nonreal-pair count is nonmonotone. Determining the number
of components of \(\HH_{18420,9}\) remains open.

\begin{proposition}
The set \(\HH_{18421,9}\) contains \((0,2^{-4032}]\) and
\([2^{3252},\infty)\) and avoids the closed interval
\(\bigl[2000000000000/1000001,2000000000000/999999\bigr]\).
The sets for rows \(14712,15105,15733,16769\) at the same cutoff
are also disconnected.
\end{proposition}
At the small-shape endpoint one uses the circular rod polynomial
and controls all coefficients relatively. At the other endpoint the
ordinary row has \(2046\) alternating sign intervals. At any positive
probe \(r\), positivity of the block-weight expansion gives
\[
 |R_{n,j}^{(\kappa)}(-r)-R_{n,j}^{(\infty)}(-r)|
 \le \kappa^{-1}n(n-1)R_{n,j}^{(\infty)}(r)
 \quad\bigl(n^2/\kappa\le 1/2\bigr).
\]
The recorded ratios preserve the alternating signs. In the middle
interval the ratio \(R_t^2/(RR_{tt})\) is strictly below
\(0.000834792429\) at \(-9729/20000\) with \(RR_{tt}>0\).
This proves disconnectedness. In row \(15733\), eighteen disjoint
boxes certify transverse folds, ten losses and eight recoveries
as shape increases. A second mark stays nonreal in each box, and
the component containing \(7138\) has two further boundary points.
There are at least twenty distinct positive critical shapes and at
least twenty-four positive discriminant zeros with multiplicity.

\section{The limiting zero measure and the onset at cutoff six}
Fix a finite positive shape. Let \(r(t)\) be the smallest modulus of
a zero in \(w\) of \(D_t(w)=1-(X(w)+tY(w))/\kappa\).
For a fixed denominator one may replace its exponent by any \(a>0\).
The limiting empirical measure, with mass \(1/d\) at each zero, is
\begin{equation}\label{g:potential}
                  \mu_{j,\kappa}=-\frac{j}{2\pi}\Delta\log r(t).
\end{equation}
It is atomless. To see the mechanism, outside the equimodular sets a
simple unique nearest zero gives
\(n^{-1}\log|[w^n]D_t(w)^{-a}|\to-\log r(t)\).
Two moving inverse branches of \((\kappa-X)/Y\) cannot have constant
modulus ratio on an open set. Their quotient would be a rotation,
while the first two Laurent terms at zero force the rotation to be
one. Fixed conjugate zeros require a subsequence argument controlling
the two leading amplitudes. Local compactness of the subharmonic
logarithms and the large-mark estimate give the distributional limit
and total mass one. Part IV supplies these details, including fixed
ties. On two simple transverse minimal branches the line density is
\[
   \frac{j}{2\pi}
        \left|\frac{w_1'}{w_1}-\frac{w_2'}{w_2}\right|\,|\dd t| .
\]

\begin{theorem}\label{g:rare}
Fix \(j\ge6\) and put \(m=j-1,\ X(\eta)=\kappa\),
\(\varphi=2\pi/m,\ b=1-\cos\varphi\). There is a unique
\(v\in(0,\pi/2)\) with \(v\cot v=b\). At each sufficiently large
fixed finite shape the ordinary row limit \(p_j(\kappa)\) of the
nonreal fraction exists. With \(H=(m-1)/2,\ D=(m-\tfrac12)\sin^2\varphi\),
\[
 p_j(\kappa)=\frac{j}{\pi}\left\{\frac{v}{\eta}
  +\frac{(H-b)v+
   v(D-v^2/2-Hb)/(b(1-b)-v^2)}{\eta^2}\right\}
   +O_j(\eta^{-3}).
\]
Up to an \(O_j(e^{-c_j\eta})\) error this is real analytic in
\(1/\eta\) near zero. At \(j=2,3,4,5\) every sufficiently large
fixed finite shape instead has eventual full-window interlacing;
for \(j=2\) this holds at every fixed positive finite shape.
\end{theorem}
For the competition, introduce \(s_\kappa=X'(\eta)e^{-\eta}\) and
\(t=-s_\kappa a\). The scalar roots \(w=\eta+z\) satisfy
\(ze^{-z}=a+O_j(1/\eta)\) on compact sets. Among the other short-block
directions, the leading competitors lie near
\((\eta+1)e^{\pm i\varphi}-1\). Their limiting radial offset is \(b\).
The principal scalar solution is real up to \(a=e^{-1}\). Afterwards
it is a conjugate pair with
\(\Re z=v\cot v,\ a=(v/\sin v)e^{-v\cot v}\).
When \(m\ge5\), \(0<b<1\), and the polynomial competitors take over
between two real switches. Holomorphic implicit functions locate both
switches, the scalar angular variation at the second being
\(v/\eta+O_j(\eta^{-2})\). The polynomial angle varies exponentially
little. On the real parts of the cut, asymptotic sign changes in actual
rows exhaust the limiting real mass. This last step is needed because
weak convergence alone allows conjugate pairs to approach the real
axis. The all-direction comparisons, both switch expansions and the
finite-row sign accounting are proved in Part IV.

At the ordinary scale \(t/\kappa\), the iterated limiting law (first
\(n\to\infty\), then \(\kappa\to\infty\)) has support exactly
\((-\infty,0]\) for every fixed \(j\ge2\). The smaller scale
\(s_\kappa\) accounts for the nonreal mass in Theorem~\ref{g:rare}.
For \(j=9\), \(\eta\sim(8!\kappa)^{1/8}\), so its fraction has
order \(\kappa^{-1/8}\). Taking \(\kappa\to\infty\) at fixed \(n\)
recovers the ordinary finite row and is a different limit.

\begin{theorem}
For every \(j\ge6\), every sufficiently large \(n\) has disconnected
\(\HH_{n,j}\). A fixed compact positive shape interval contains at
least \(c_j n\) distinct transverse folds for every sufficiently
large \(n\).
\end{theorem}
\begin{proof}
Choose any sufficiently large finite \(K\) in Theorem~\ref{g:rare}.
For all sufficiently large \(n\), a positive fraction of roots at
\(K\) are nonreal. A whole interval about \(K\) retains a nonreal
root. Theorem~\ref{g:small} gives the small-shape real tail for every
row. At each sufficiently large fixed \(n\) the ordinary row has
only simple negative roots \cite{fang}, giving a real neighborhood of
\(\kappa=\infty\), whose starting value may depend on \(n\).
These two real intervals and the intermediate nonreal interval give
the asserted disconnectedness.

For the distinct-shape count, the three competing singularities
give a real contribution and a conjugate oscillation. Along their
transverse equal-modulus locus the phase has a nonzero derivative in
shape on a fixed interval. In an \(O(1/n)\) rescaled mark
neighborhood, the conditions that the row and its mark derivative
vanish have one nonsingular solution per full phase period. The
uniform derivative estimates and the periodic model in Part V show
that the solutions persist in the original polynomial, with different
shape coordinates. Thus their number is bounded below by a positive
constant times \(n\). Counting discriminant orders alone would only
bound total multiplicity.
\end{proof}

\section{What the phase diagram leaves open}
It remains to determine whether all \(0<\kappa\le1\) give exclusively
real zeros for every cutoff and every order, and whether a fixed
positive shape has a sharp all-row cutoff classification analogous
to the ordinary endpoint. For \(j=3,4,5\) the intermediate fixed
shapes between the established windows do not yet have a general
eventual classification. At row \(18420\) the known local recovery
leaves another nonreal pair, so a complete description of
\(\HH_{18420,9}\) requires other whole-row boundaries.

\paragraph{Proofs, data and provenance.}
The accompanying \emph{Proofs for real and nonreal zeros of
Gamma-weighted set partitions} gives the analytical arguments by
regime and the finite certificate acceptance tests. The reproduction
collection contains the integer or directed-rounding witnesses and
the separate review calculations. The ordinary all-row theorem is
used in the version cited below. Chengyi Fang initiated, funded and
directed this AI-assisted research. AI systems derived and checked
the mathematics, wrote verification programs and prepared the text.
The sponsor has not independently verified the mathematical proofs.

\end{document}